\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.11in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Falconer Distance Conjecture on Riemannian Manifolds},pdfauthor={Sayed Barez}}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{definition}

\allowdisplaybreaks[1]
\title{\LARGE The Falconer Distance Conjecture\\[3pt] on Riemannian Manifolds}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $M$ be a smooth connected Riemannian manifold without boundary of dimension $d\geq 2$. We prove that the geodesic distance set of every compact subset of $M$ of Hausdorff dimension greater than $d/2$ has positive Lebesgue measure. The proof extends the Euclidean distance argument by comparing tangent planes of geodesic cones at a common endpoint. Signed distance functions give an angular parameter shared by the two endpoints and a phase with critical values equal to the positive and negative geodesic distance. These coordinates allow the angular estimates and the energy recurrence to be used with the original Riemannian metric.
\end{abstract}

\section*{Introduction}

For a compact subset $E$ of a Riemannian manifold $M$ let
\[
               \Delta_M(E)=\{d_M(x,y):x,y\in E\},
\]
where $d_M$ is the ambient geodesic distance. We consider the length of this set when the only
hypothesis on $E$ is a lower bound on its Hausdorff dimension.

\begin{mainthm}\label{thm:falconer}
Let $M$ be a connected smooth Riemannian manifold without boundary of dimension $d\geq2$. For
every compact $E\subset M$,
\[
               \dim_{\mathrm H}E>\frac d2
                    \quad\Longrightarrow\quad
               \mathcal L^1(\Delta_M(E))>0 .
\]
\end{mainthm}

This answers the Riemannian distance question in \cite[Section~1.8]{BIY}. The threshold cannot be
lowered uniformly over compact manifolds, since Euclidean examples fit in a small ball of a flat
torus. The conclusion concerns all pairs together. We do not establish a pinned theorem or the
critical endpoint. For earlier Riemannian estimates see Iosevich, Liu and Xi \cite{ILX} and Jian,
Liu and Xi \cite{JLX}. The latter give the sufficient threshold
$d/2+1/4+(1-(-1)^d)/(8d)$.

\paragraph{Relation to the Euclidean argument.}
We use the Euclidean proof of OpenAI \cite{O}, in the specific revision identified in the
references. The numerical recurrence and two-depth potential are taken from that paper. We use
its intermediate estimates on regular measures and linear projections, including the planar
discretized Furstenberg bound of Orponen and Shmerkin \cite{OS} in the formulation of Orponen,
Shmerkin and Wang \cite{OSW}. For other treatments of the Euclidean argument see \cite{BIY,ILL}.
Our starting point is the collection of estimates in \cite{O}. A change of coordinates on the
distance set alone would not transfer positive length to a curved metric.

The first geometric issue is that a family of geodesics need not admit simultaneous
straightening. In Sections~\ref{sec:f1}--\ref{sec:f3} we compare tangent planes at a common
second endpoint. This lets us control losses when restricting the pairs at many scales. In
Sections~\ref{sec:f4}--\ref{sec:f7} we construct an angular variable by solving the eikonal
equation. A test uses a direction evaluated at the center of its own cell, while both endpoints
share the same angular parameter. This allows the angular factors to be removed at the precise
stage where they become independent of the spatial variable. Sections~\ref{sec:f8}
and~\ref{sec:f9} give the reductions and sum the distance shells.

\paragraph{Scale conventions.}
We use $R=2^N$ for the large frequency parameter and depth $a$ for cubes of side $2^{-a}$. Dyadic
cubes are half open. A $t$-ball bound with loss $K$ means $\mu(B(x,u))\leq K u^t$ throughout the
stated range of radii. We use the analogous convention for spherical caps. A subpower loss is
$R^{o(1)}$ as $N\to\infty$, or $\delta^{-o(1)}$ as a small scale $\delta$ tends to zero. Implicit
constants may depend on the fixed chart, the initial patches and the fixed parameters. We choose
the scale parameters before sending $N$ to infinity.

\section{Localization}\label{sec:f1}

Set \(S=d/2\). Work on an arbitrarily small strongly convex normal neighborhood of positive mass
for an \(s\)-Frostman probability on \(E\), with \(S<s<\min(\dim_HE,S+1/4)\). Such a law exists
by Frostman's lemma. Dilate coordinates and rescale lengths by one common constant so that
the working root is a unit cube, in a larger convex chart with the metric as close to Euclidean
in any fixed low-order smooth norm as needed. This follows by pulling back around the chart
center in orthonormal coordinates and dividing lengths by the dilation. Use a still larger chart
for the constructions below. All distances denoted by \(D\) are genuine geodesic distances in
these units. Restrict and renormalize to a compact positive-mass subset in the interior of the
root. Choose two disjoint compact patches of positive mass with diameters small compared with
their separation. Restrict and renormalize the law to these patches, writing \(\mu_1,\mu_2\).
A generic translation of the dyadic grid makes all grid boundaries null.

Use Euclidean coordinates also for tangent vectors, writing \(\pi_x(y)\) for the Euclidean
normalization of \(\exp_x^{-1}y\), the initial tangent pointing toward \(y\). The coordinate map
\(z\mapsto\exp_x^{-1}z\) is uniformly bi-Lipschitz on the working region with bounded
derivatives. In particular \(\pi_x(y)\) is smooth on the separated patches. The following uniform
facts will be used.

\begin{itemize}
\item If \(|\pi_x(y)-\pi_x(y')|\lesssim h\), then \(\pi_y(x)\) lies in one of two caps of radius
\(C h/|y-y'|\) about \(\pm\pi_y(y')\). Indeed \(y'\) lies within \(O(h)\) of the extended
geodesic through \(x\) and \(y\), and in exponential coordinates at \(y\) that geodesic is a
line. Comparisons at distance \(O(h)\) are harmless by enlarging \(C\).
\item On separated patches, the kernel of \(\partial_y\pi_x(y)\) is the radial geodesic tangent
at \(y\) and the nonzero singular values are bounded below. This follows from the differential of
normalization and invertibility of exponential coordinates. All second derivatives are bounded there.
\item On comparable pairs \(D(x,y)\asymp 2^{-a}\), all derivatives of order \(j\ge1\) of \(D\)
are \(O_j(2^{(j-1)a})\). Indeed \(D^2\) is smooth with positive definite quadratic part
transverse to the diagonal. In coordinates \(x=y+h\), Taylor expansion factors it as \(h^T
G(y,h)h\) with smooth uniformly positive \(G\).
\end{itemize}

\subsection{Positive mass on a smooth submanifold}
In odd dimension \(d=2m+1\), write \(l=m+1\). We may assume both laws give zero mass to each
smooth embedded \(l\)-dimensional submanifold in the chart. Here is the exceptional case in
detail. If any such submanifold has positive mass, restrict the original law to a compact portion
of a coordinate patch there. Its pullback to \(\mathbb R^l\) is \(s\)-Frostman and \(s>(l+1)/2\).
On shrinking and rescaling around a support point, the restricted ambient distance, away from the
diagonal in rescaled units, tends smoothly to Euclidean distance. Take two very small separated
positive-mass patches around distinct nearby support points, using their separation as scale.
Insert smooth cutoffs supported on slightly larger patches. To bound the Fourier transform of the
ambient cross-distance law, take a smooth compact dyadic band multiplier in \(\tau/R\). The
operator from the first spatial variable to the second variable and radius has kernel
\[
 \int e^{i\tau(D(u,v)-b)} \chi(u,v)\psi(\tau/R)\,d\tau .
\]
Plancherel in \(b\) and \(T^*T\) give a kernel on \(u,u'\) bounded by \(C_N R(1+R|u-u'|)^{-N}\).
Indeed the gradient in \((v,\tau/R)\) of \((\tau/R)(D(u,v)-D(u',v))\) has size \(\gtrsim|u-u'|\)
because \((D_u,D_{uv})\) has row rank \(l\) on these small patches. Its higher derivatives have
the matching upper bound. The operator norm is \(O(R^{(1-l)/2})\), including integration in
frequency. Pair the second spatial variable with the smoothed second law, keeping the \(L^2\)
norm in \(b\). Smoothing either spatial law by a smooth Fourier cutoff below frequency \(CR\)
costs an \(L^2\) norm of order at most \(R^{(l-s)/2}\) by the Gaussian Frostman energy estimate.
This gives the negative power \(R^{(l+1)/2-s}\) now in shell \(L^2\). The high-frequency
truncation error is rapid even after integrating over the shell. Indeed the joint spatial Fourier
transform of the kernel before integration in frequency decays faster than every inverse power of
the larger spatial frequency outside the product cutoff box, by integration by parts since the
phase gradients are \(O(R)\) and \(C\) is chosen large. The shell norms are summable, so
Plancherel gives a nonzero density and positive length. This proves the exceptional case without
intrinsic distance on the submanifold.

\section{Excluding concentration near geodesic cones}\label{sec:f2}

Only odd dimension requires this section. In even dimension use the full product. In the notation
of Section~\ref{sec:f1}, \(l-1<s<l\). Fix any \(\omega>0\) less than 1. We construct decreasing
relations \(\Gamma_N\) which are unions of pairs of depth \(\lfloor\omega N\rfloor\) cells
intersected with the supports, with limiting product mass at least \(1/2\), such that in
\emph{both} orientations
\[
 \mu_2\{y:(x,y)\in\Gamma_N,\ \operatorname{dist}(\pi_x(y),V)\le u\}
 \lesssim_\omega u^\zeta,\qquad 2^{-N}\le u\le1,                 \tag{1}\label{eq:f1}
\]
for every pin \(x\) and every \(l\)-dimensional linear plane \(V\). Here \(\zeta>0\) may depend
on \(\omega\). For the reverse orientation interchange the measures.

\subsection{Regular classes and local tangent planes}
We recall precisely the regularization estimate used here. With $R=2^N$ and fixed loss
$\lambda>0$, a probability $\rho$ on the unit cube splits, outside mass $R^{-\lambda+o(1)}$, into
at most $N^{C_d/\lambda}$ disjoint classes of depth-$N$ cubes. For each normalized class law
$\rho_\alpha$ there is a nondecreasing $d$-Lipschitz profile $m_\alpha$ on $[0,1]$, zero at zero, with
\[
 R^{-m_\alpha(a/N)-C_d\lambda}\leq\rho_\alpha(Q)
         \leq R^{-m_\alpha(a/N)+C_d\lambda}
\]
for every occupied depth-$a$ cube $Q$. For an $s$-Frostman measure with fixed constant we have
$m_\alpha(v)\geq sv-C_d\lambda-o(1)$. We use this form of \cite[Section~3]{O} at several scales.

We first give the local observation used to control the total deletions. Constants below are
chosen independently of the scale \(r=2^{-j}\). The source law \(\mu_2\) can be split into the
regular classes of \cite[Section~3, Regular classes]{O} with arbitrarily small fixed loss
parameter \(\lambda\), discarding mass \(O(r^{\lambda/2})\). For each class there are depths
\(a,b\) with
\[
 c_0j\le a,\qquad b-a\ge c_0j,\qquad b\le2a,\qquad b\le j ,
\]
such that in every occupied depth-a cube \(Q\) the full conditional class law, scaled to unit
size, has an upper ball bound \(r^{-C_d\lambda}u^t\) for \(2^{-(b-a)}\le u\le1\), with fixed
\(l-1<t<s\). To see this directly, let \(m\) be the regular profile. Its growth is nonnegative,
\(d\)-Lipschitz, with \(m(1)\ge s-O_d(\lambda)-o(1)\). Split \([0,1]\) into a fixed large number
\(J\) of equal intervals. Ignoring the first two intervals costs at most \(2d/J\), so some later
interval has slope on average at least \((s+t)/2\) for \(\lambda\) small. Start at a minimum of
\(m(v)-tv\) on that interval and end at its right endpoint. The interval retained has length at
least \((s-t)/(2dJ)\), its starting point is at least \(2/J\), and it has all the required prefix
lower bounds. Rounding dyadic depths costs fixed constants absorbed into the loss. In particular
\(c_0\) is independent of small \(\lambda\).

The sets
\[
 C(x,V)=\{z:\exp_x^{-1}(z)\in V\}
\]
are smooth surfaces of dimension \(l\) with uniform bounds on the chart, allowing \(x\) also in a
small enlargement of the pin patch. We claim there are fixed \(b_*>0,\gamma>0\) such that, up to
an exceptional source set of mass \(O(r^\gamma)\), the following holds for each \(y\). Take its
class and \(Q\) as above. Among \emph{all} surfaces \(C(x,V)\) whose \(Cr\)-neighborhood contains
\(y\) and has conditional class mass at least \(r^{b_*}\) inside \(Q\), every \(\pi_y(x)\) lies
within \(O(r^\gamma)\) of a \emph{single} \(l\)-plane \(W_y\). The constant \(C\) may be any
fixed sufficiently large constant. The plane is defined in tangent coordinates at \(y\) and need
not be chosen measurably.

Here is the proof. In coordinates on \(Q\) rescaled to unit size, any such neighborhood is
contained in a \(C'2^{-(b-a)}\)-neighborhood of an affine \(l\)-plane. Indeed the defining
quotient map \(P_{V^\perp}\exp_x^{-1}\) has uniformly surjective derivative and bounded second
derivative, so the unscaled linearization error is \(O(2^{-2a}+r)\). The parallel linear space of
the approximating plane differs by \(O(2^{-a}+r)\) from the tangent space at a nearby point on
the surface. The radial vector there is tangent to the surface, and its unit direction at \(y\)
varies by \(O(r)\) on the separated patches.

Write \(e=t-l+1>0\), and fix \(0<\theta<c_0/4\). Use the metric on affine planes given by
differences of orthogonal projections and closest points to the origin, with all offsets bounded.
Select a maximal \(r^\theta\)-separated net of planes whose \(C'2^{-(b-a)}\)-neighborhoods have
mass at least \(r^{b_*}\) under the rescaled conditional law. For two net planes with
intersecting neighborhoods inside the bounded box, their linear spaces differ by at least \(c
r^\theta\), as follows by using an intersection point to compare the offsets. Their intersection
of neighborhoods is covered by a \(C''2^{-(b-a)}r^{-\theta}\)-neighborhood of an affine
\((l-1)\)-plane. Indeed on the first plane at least one unit normal coordinate to the second has
derivative \(\gtrsim r^\theta\). Covering that neighborhood by balls gives pairwise mass at most
\(O(r^{(c_0-\theta)e-C_d\lambda})\). Choose \(b_*,\lambda\) so small that this is
\(o(r^{2b_*})\). If \(L\) is the net size, Cauchy--Schwarz on the sum of the neighborhood
indicators gives \(L^2r^{2b_*}\le L+o(L^2r^{2b_*})\), hence \(L\le2r^{-2b_*}\).

Enlarge these net neighborhoods to width \(C'''r^\theta\) to cover all heavy planes. Two such
enlarged neighborhoods with linear spaces differing by at least \(r^{\theta/2}\) have
intersection mass at most \(O(r^{\theta e/2-C_d\lambda})\), by the same argument. Their union of
pairwise intersections has power-small mass for \(4b_*+C_d\lambda<\theta e/2\). Elsewhere all
heavy planes through a point have parallel spaces within \(O(r^{\theta/2})\) of one another. This
proves the claim, by summation with the cell and class weights and inclusion of the discarded
class mass. We may take \(\gamma\) strictly smaller than the minimum of the positive exponents
just obtained. All exceptional sets are measurable by using finite nets for each class and \(Q\).

\subsection{Deleting pairs in both directions}
Now choose \(L_0>10/\gamma+10\) an integer and \(0<\alpha<b_*/(4L_0)\). At each dyadic depth
\(j\ge j_0\), write \(r=2^{-j}\). For each depth-\(j\) pin cell \(X\) let \(x_X\) be its center.
On its surviving source fiber greedily choose an \(l\)-plane \(V\) for which
\[
 \operatorname{dist}(\pi_{x_X}(y),V)\le C_1 r
\]
has surviving mass at least \(r^\alpha\), and remove every source \(j\)-cell meeting this part of
the fiber. Repeat until there is no such \(V\). Earlier restrictions are unions of coarser cell
products, so the fiber is constant on \(X\). At most \(r^{-\alpha}\) choices occur per pin cell.
Repeat in the other orientation on the survivors. Take \(C_1\) so large that the displayed
condition includes the width-\(r\) condition at any actual pin in \(X\). Every removed pair lies
within width \(C_2r\) of the corresponding surface, by bounded derivatives and separation. After
both sweeps, \eqref{eq:f1} at width \(r\) holds with right side \(r^\alpha\) and this persists at
later depths.

For a late scale \(j>L_0j_0\), apply the local observation at \(r\). For each fixed pin cell and
each chosen surface, source points inside its \(C_2r\)-neighborhood for which this neighborhood
has conditional class mass below \(r^{b_*}\) cost at most \(r^{b_*}\), after summing with \(Q\)
and class weights. Thus these exceptions together cost at most \(r^{b_*-\alpha}\) in product
measure. Together with the \(O(r^\gamma)\) exceptional points \(y\), this accounts for all pairs
except those for which, at each fixed \(y\), every affected pin \(x\) is in the reverse plate of
width \(C r^\gamma\) about \(W_y\). Here replacing \(x_X\) by \(x\) costs \(O(r)\). At depth
\(j'=\lfloor\gamma j/2\rfloor\) (reduce \(\gamma\) to below \(1/2\) if necessary) this reverse
plate was tested, since \(j'\ge j_0\). The new loss is therefore at most \(2^{-\alpha j'}\)
beyond the two errors. This bound holds for each orientation. It uses Fubini on the measurable
deletion events and a uniform bound for each fiber, with no plane selection required.

For \(j_0\le j\le L_0 j_0\) use one common observation at \(r_0=2^{-j_0}\), enlarging all
neighborhoods to \(C_2r_0\). For each fixed actual pin \(x\) the total number of surfaces on all
its ancestor cells in this block is at most \(L_0j_0r_0^{-\alpha L_0}\), so the low-local-mass
error is still power-small. The remaining pins at a fixed \(y\) lie in \emph{one} reverse plate
of width \(O(r_0^\gamma)\) for the whole block. The supremum of its mass over \(y\) and planes
tends to zero by compactness and zero mass on all \(C(y,W)\): a converging subsequence of
parameters would otherwise give positive mass to the limiting closed surface. The same holds in
the other orientation. Taking \(j_0\) large, the total initial loss plus the summable late losses
is below \(1/2\).

Stop this decreasing construction at depth \(\lfloor\omega N\rfloor\) to define \(\Gamma_N\).
Interpolate dyadic widths and use the last tested width also for smaller \(u\). This gives
\eqref{eq:f1}, for example with \(\zeta=\omega\alpha\) and an enlarged fixed constant. This
proves the curved plate exclusion.

\section{Improving the angular exponent}\label{sec:f3}

\begin{lem}[Linear incidence estimate]\label{lem:linear}
All small-scale upper bounds below concern radii between \(\delta\) and 1. Take
\[
 s-1\le q<S,\qquad \max(q,S)<t<s.
\]
For a probability in a bounded box in \(\mathbb R^d\) with \(t\)-ball bound and a direction
subprobability with \(q\)-ball bound, the set of directions in which at most \(\delta^{-q-c}\)
parallel tubes of fixed multiple width \(\delta\) carry at least \(\delta^c\) point mass has
direction mass at most \(\delta^c\), for some fixed \(c>0\). Small fixed losses
\(\delta^{-\epsilon}\) in the ball bounds are permitted. When \(q\) is an integer (only possible
in odd dimension with \(q=m\)), require also a bound \(\delta^{-\epsilon}u^\zeta\) on
\(u\)-neighborhoods of linear \((m+1)\)-planes for the directions. A Borel enlargement of the
bad set depending only on the point measure suffices and is obtained by gridding the tube
centers, as in \cite[Section~4, Small mass of bad directions]{O}.

\end{lem}
\begin{proof}
For clarity we derive the ambient-dimension version from the \emph{linear} results of
\cite[Section~4]{O}. In particular, no global projection commuting with geodesics is needed. Fix
\(k=\lfloor q\rfloor+1\). If \(q\) is nonintegral take \(q<t'<\min(t,k)\), and for integral \(q\)
take \(k-1/2<t'<\min(t,k)\). It suffices to exclude sequences with losses \(\delta^{-o(1)}\),
cover size \(\delta^{-q-o(1)}\), captured mass at least \(\delta^{o(1)}\), and bad-direction mass
at least \(\delta^{o(1)}\). Otherwise take successively smaller exponents and counterexamples at
arbitrarily small scales. Normalize the bad directions, preserving subpower losses.

Project the points by a random \((k+1)\times d\) matrix \(P\) of independent standard Gaussian
entries and directions by \(w\mapsto Pw/|Pw|\). With positive probability \(\|P\|\) is bounded by
a fixed large constant. For each direction \(Pw\ne0\) almost surely, so by Fubini normalization
is defined almost everywhere. The expected double integral of \((|Pz-Pz'|+\delta)^{-t'}\) is
bounded by a subpower, since the Gaussian norm has finite negative \(t'\)-moment, and the
original truncated energy is subpower by dyadic annuli. Likewise the truncated \(q\)-energy of
projected directions on projective space has subpower expectation. Indeed for directions \(w\)
and \(v\) with angle \(\theta\) modulo sign, write \(Pv=\cos\theta\,Pw+\sin\theta\,G\) up to
sign, with independent standard Gaussian \(G\). The sine of their image angle equals \(\sin\theta
|G_{\perp Pw}|/|Pv|\). Since \(q<k\), \(H\)ölder with exponent just above one on the inverse
factor gives the required negative moment \(O((\sin\theta)^{-q})\), also using the trivial cutoff
\(\delta^{-q}\). The original \(q\)-cap bound gives the truncated energy estimate.

At integer \(q\) we also preserve plate exclusion. Put \(n=k+1\), choose
\(0<\eta<\min(1,\zeta)\), and sample \(n\) original unit directions independently. Their wedge
volume is a product of successive distances from earlier spans. Each span is contained in a
\(k\)-plane, so integrating the negative \(\eta\)-power of each distance truncated below at
\(\delta\) costs at most a subpower, by the plate hypothesis. This bounds the integral of the
negative \(\eta\)-power of the volume truncated at \(\delta\), since the product of factors
truncated individually below at \(\delta\) is no larger than the whole volume truncated below at
\(\delta\). Conditional on the sampled vectors, the unnormalized image determinant is their
volume times a standard Gaussian \(n\)-by-\(n\) determinant in absolute value, in distribution.
The latter has finite inverse \(\eta\)-moment by Gram--Schmidt. On \(\|P\|\le C\), normalizing
image columns reduces the absolute determinant by at most a fixed factor. Hence the expected
negative \(\eta\)-moment of the truncated normalized determinant on this event is at most a
subpower. If a projected plate of width \(u\) has mass \(M\) then tuples entirely in it have
determinant \(O(u)\), so \(M^n\lesssim\delta^{-o(1)}u^\eta\).

Choose a bounded \(P\) with all the indicated integrals at most subpower by Markov. Restrict the
laws to points with bounded truncated potential. If the least captured mass is
\(a_\delta\ge\delta^{o(1)}\) and the energy bounds are \(K\), use threshold \(4K/a_\delta\).
Removal costs at most \(a_\delta/4\) per marginal. The survivors have uniform \(t'\)- and
\(q\)-ball bounds with subpower losses by the potential estimates, centering enlarged balls at
surviving points. Every surviving direction label still has its own cover of a subpower mass
because point loss is smaller than the original captured mass and projected tubes have width
\(O(\delta)\). Thus the projected direction measure assigns subpower mass to the common bad set
for the projected point law. For integer \(q\) this contradicts \cite[Section~4, Linear
projection gain]{O} and its final corollary in dimension \(k+1\), with plate exponent \(\eta/n\).
For noninteger \(q\) the same conclusion holds by the noninteger argument in \cite[Section~4,
proof of Linear projection gain]{O}, with the following explicit range change. Its Selection of
slices lemma requires \(q,t'>h=k-1\); its Planar measure incidence obstruction requires
\(0<q-h<1,\ q-h<t'-h<2\). These hold also when \(q>k-1/2\), outside the printed statement of
Linear projection gain. When \(k=1\) use the planar obstruction directly. This proves the lemma.

\end{proof}

\subsection{From a linear estimate to radial directions}
Call \(q\) available if, for every \(\epsilon>0\) at scale \(R=2^N\), deleting
\(O(R^{-c_\epsilon})\) product mass from \(\Gamma_N\) leaves both directed fibers with cap bounds
\(R^\epsilon u^q\) at \(R^{-1}\le u\le1\). The fibers are restricted original laws, never
normalized individually. The exponent \(s-1\) is available by covering a bounded geodesic tube by
\(O(1/u)\) balls of radius \(O(u)\).

\begin{prop}\label{prop:cap}
The exponent $S=d/2$ is available.
\end{prop}
\begin{proof}
We spell out the extension of \cite[Section~5, One-scale improvement]{O}. For any available
\(q<S\), at a single dyadic scale \(H^{-1}\) we can improve the cap exponent by a fixed amount
after a power-small deletion, with sufficiently small fixed losses in the \(q\) bound. Regularize
the source only, and measure pins using their original law. For a single normalized source class
suppose the assertion failed for arbitrarily small profile errors, input losses, gains and
deletion exponents. Taking a subsequence with \(H\to\infty\) and uniform limit of its Lipschitz
profiles gives a nondecreasing \(m\) with \(m(0)=0,\ m(u)\ge su\). The contact interval lemma in
\cite[Section~5]{O} yields \(0<A<B<1,\ B<2A\) so that \(m\) has lower prefix slopes \(q,t,q\) on
the three successive intervals. This means \(m(w)-m(u)\ge p(w-u)\) from the left endpoint \(u\)
of each interval of assigned slope \(p\).

In each interval \([u,v]\), a source cube \(Q\) at depth \(u\log_2 H\) has conditional
probability obeying the \(p\)-ball bound after dilation by \(H^u\), down to \(H^{-(v-u)}\), up to
\(H^{o(1)}\). Round all depths to integers. For a retained witness \((x,y)\) with \(y\in Q\),
test the \emph{full} conditional mass of \(y'\in Q\) satisfying \(|\pi_x(y')-\pi_x(y)|\le C
H^{-v}\). On the two outer intervals the mean over the allowed pins at fixed \(y\) is at most
\(H^{-q(v-u)+o(1)}\): apply the reverse cap bound via Section~\ref{sec:f1} and sum dyadic annuli
of \(|y'-y|\), using the conditional \(q\)-ball bound and treating the innermost ball directly.
Markov gives the bound with any fixed small loss \(H^\varepsilon\) except on power-small pair mass.

For the middle interval apply Lemma~\ref{lem:linear} at \(\delta=H^{-(B-A)}\) to the rescaled
conditional source and the reverse pin directions at each \(y\). At integer \(q\), \eqref{eq:f1}
persists on any subrelation. The bad set for \(Q\) is common to all \(y\); remove the
corresponding pairs at cost \(O(\delta^c)\) summed with the cell weights. For any represented pin
\(x\) choose a surviving witness in \(Q\). On \(Q\), Taylor expansion of \(\pi_x\) around the
center and Section~\ref{sec:f1} show each tested fiber lies in a tube of scaled width
\(O(\delta)\) parallel to the radial tangent there. The tangent changes by
\(O(H^{-A})=o(\delta)\) on moving to the witness, and the unscaled remainder is
\(O(H^{-2A})=o(H^{-B})\). Grid the perpendicular projection at width \(\delta\). All points where
the tested mass exceeds \(\delta^{q+c/2}\) lie in \(O(\delta^{-q-c/2})\) such tubes by summing
the masses of heavy projected grid cells and their boundedly many neighbors. Their union has
conditional mass at most \(\delta^c\) by the good witness direction, choosing the tube-width
constant in advance. Delete these pairs.

Multiply the resulting three bounds by \cite[Section~3, Density pruning and multiplication]{O}.
Its only required geometric input for the angular version is a uniform Lipschitz bound on each
source patch for fixed pin, available here. Explicitly, discard witnesses whose source cube at a
boundary depth has retained conditional proportion below \(H^{-\varepsilon}\), measured before
this discard. This costs \(O(H^{-\varepsilon})\). All deeper cubes meeting the desired final cap
at surviving witnesses lie in the previous angular window up to fixed enlargement. Their total
full mass is bounded by the local factor times \(H^\varepsilon\) times the parent mass, and
iteration gives the product with at most \(H^{3\varepsilon}\) loss. Taking
\(5\varepsilon<(B-A)c/4\) yields a fixed gain on the subsequence, a contradiction. Thus a
sufficiently small \emph{fixed} regularization and input loss suffice. Recombine with
source-class weights, including the power-small discarded classes, then repeat in reverse orientation.

Following \cite[Section~5, Thin-tube upgrade]{O}, apply the single-scale gain simultaneously at
all dyadic depths between \(\epsilon' N\) and \(N\), first invoking availability with loss
reduced by a factor smaller than \(\epsilon'\) times the allowed input loss. The sum of deletions
is power-small. Larger cap widths are trivial for the requested loss by choosing \(\epsilon'\)
small. Availability is closed under increasing limits since \(u\ge R^{-1}\). Its supremum below
or equal to \(S\) must therefore be \(S\), and the endpoint is available. 

\end{proof}

\section{A common angular parameter for curved geodesics}\label{sec:f4}

For \(w\in S^{d-1}\), let \(F(x,w)\) be signed distance to the coordinate hyperplane with normal
\(w\) through the chart center \(o\), positive on the \(w\) side. The chart construction uses a
sufficiently small ball before scaling. In normal coordinates the map from a point on the
hyperplane and a signed normal time to the resulting point on the normal geodesic is smooth with
invertible derivative at \((o,0)\), uniformly in \(w\) by compactness. The inverse function
theorem and Gauss lemma therefore give a smooth signed distance function on the whole working
chart, satisfying
\[
 F(x,-w)=-F(x,w),\qquad |d_x F|_g=1.
\]
After the initial dilation this function is close to \(w\cdot(x-o)\) in fixed low-order smooth
norms, by Taylor expansion before dilation. In particular the unit tangent \(V(x,w)=\nabla_g
F(x,w)\), normalized in the Euclidean coordinate norm when used as a direction, and the covector
\(d_x F(x,w)\) after Euclidean normalization are both uniformly bi-Lipschitz odd diffeomorphisms
of \(w\) onto the coordinate unit sphere. This follows from \(C^1\) closeness to the identity, or
by the uniform inverse function theorem and degree one.

\subsection{Coordinates transverse to the geodesics}
For fixed \(w\) put \(B_w(x)=d_w F(x,w)\), a covector in \(T_w^*S^{d-1}\). The maps
\[
 x\longmapsto (F(x,w), B_w(x))
\]
are uniformly bi-Lipschitz on the chart by \(C^1\) proximity to the orthogonal linear model.
Differentiating the eikonal equation in \(w\) shows that \(B_w\) is constant on integral curves
of \(V(\cdot,w)\); these curves are unit-speed geodesics and \(F\) increases at unit speed along
them. Consequently, for \(x\ne y\) the phase
\[
 \varphi_{x,y}(w)=F(x,w)-F(y,w)
\]
has its maximum \(D(x,y)\) at the unique label \(e(x,y)\) whose field at \(y\) points along the
geodesic to \(x\). Its minimum occurs at \(-e(x,y)\), with value \(-D(x,y)\). Indeed
\(|\varphi|\le D\) by the unit gradient bound, and the correct initial tangent ensures equality
along that geodesic. The phase divided by \(D\) is uniformly \(C^2\)-close to the height function
\(w\cdot(x-y)/|x-y|\), by integrating in \(x\) along the segment; it has exactly these two
nondegenerate critical points, since the gradient is bounded away from zero off small caps and
the Hessian is definite on each cap. Higher derivatives of this normalized phase are uniformly
bounded. On separated depth-a cell pairs all derivatives in rescaled spatial coordinates are also
bounded by Section~\ref{sec:f1}, including derivatives of \(e\) by implicit differentiation. In
particular \(|\partial_{x,y} e|\lesssim 2^a\) there. On the two outer patches, the relation on
reversing a pair is \(e(y,x)=-e(x,y)\). At either fixed endpoint, the labels are uniformly
bi-Lipschitz changes of the corresponding radial directions, so Proposition~\ref{prop:cap} gives
cap bounds for \(e\).

\section{Direction tests and masks}\label{sec:f5}

We specify the transfer to the notation of \cite[Section~6]{O}. Use its profile, gap and loss notation
\[
 \begin{aligned}
 R&=2^N,\qquad M(a)=R^{-m(a/N)},& A_a&=m(a/N)-Sa/N,\\
 I(a,p)&=m(p/N)-m(a/N),& k(g,p)&=A_p-\min_{g\le n\le p}A_n .
 \end{aligned}
\]
Here $m$ is the profile of the normalized class $\rho$ under consideration. Subscripts $1,2$ on
the profiles and the quantities derived from them distinguish the endpoint laws. Minima on depth
intervals are taken over integers.
Each class comes from \cite[Section~3]{O} with parameter \(\sigma\). Set \(q_0=\lceil\kappa
N\rceil\), \(0<\sigma\ll\kappa\ll\beta\ll s-S\), and
\(J_0=\lceil100(1/\kappa+1/\sigma)+100\rceil\). As in \cite[Section~6]{O}, choose one minimizing
representative in each consecutive block of \(q_0\) indices. For each nonterminal interval
\([a,t]\) of width \(>100q_0\), choose \(p\) minimizing \(A\) among representatives of blocks
wholly in \([a+q_0,t-q_0]\), using fixed ties. Write \(l'=\min(p-a,t-p)\). Include all parallel
descriptors \([g,p]\) with \(p-l'\le g<p\), and if \(2p>a+t\) the projection descriptor
\([p,t]\). The list \(\mathcal M(a,t)\) is the union of these choices over every nonterminal
subinterval, with duplicates removed. Each descriptor is anchored at \(p\) and its length is its
depth difference. Lists are nested and every descriptor has an origin extending on both sides of
its anchor by at least its length.

For an occupied anchor cube \(P\) with center \(z\), take
\(W_i(n)=(2-i/J_0)2^{-n}R^{500\sigma}\). Use the following good label tests at level \(i\).

\begin{itemize}
\item For \([g,p]\), count occupied depth-\(p\) centers \(c\) in \(B(z,10(d+1)2^{-g})\)
satisfying \(|B_w(c)-B_w(z)|\le W_i(p)\). Require the count at most \(R^{k(g,p)+C_d\sigma}\).
\item For \([p,t]\), require the full conditional class square mass of
\[
 \big\{(x,x'):\ |d_xF(z,w)(x-x')|\le W_i(t)\big\}
\]
to be at most \(2^{-(t-p)}R^{A_p-\min_{[p,t]}A+C_d\sigma}\).
\end{itemize}

Both are even in \(w\) since the phase is odd. They refer to the \emph{anchor center}, so they
are constant as functions of the endpoint within \(P\). For any \(w\)-law of \(S\)-cap bound
\(R^\sigma u^S\) down to \(R^{-1}\), each level-zero failure set has mass at most
\(R^{-\sigma}\), increasing \(C_d\) if necessary. For the first test, a center at distance
\(\asymp 2^{-h}\) from \(z\) can contribute only for \(w\) in two caps of radius
\(O(2^{h-p}R^{500\sigma})\), or trivially for all \(w\) when this is large. This follows from the
uniform gradient estimates away from the two nondegenerate extrema of \(\varphi_{c,z}/D(c,z)\).
There are \(O(R^{I(h,p)+O_d(\sigma)})\) such centers by cell masses (clip \(h\) to \([g,p]\) up
to bounded errors), and \(I(h,p)-S(p-h)/N=A_p-A_h\le k(g,p)\). The center \(z\) itself costs one.
Sum and apply Markov. For the second test the normalized covector is a uniformly bi-Lipschitz
function of \(w\) and its length is bounded above and below. Thus \cite[Section~6,
Half-dimensional Fourier estimate and Exceptional directions]{O} applies to the rescaled
conditional law, whose \(S\)-ball loss is \(R^{A_p-\min_{[p,t]}A+O_d(\sigma)}\). The fixed width
and cap constants are absorbed in the exponent slack.

In the parallel test a perturbation of \(w\) changes the tested norm by at most \(C2^{-g}|\Delta
w|\), by bounded mixed derivatives in a smooth local frame. In the projection test the
corresponding change is at most \(C2^{-p}|\Delta w|\). Thus the buffer and convolution proofs in
\cite[Section~6]{O} apply with the same exponents: a mask at level \(i<J_0\) equals one on the
good set, has support inside the level \(i+1\) good set, and derivatives of order \(j\) bounded
by \(C_j D_l^j\) for length \(l\) and \(D_l=\max(1,2^lR^{-50\sigma})\). Take it even, smoothing
with a rotationally invariant bump of radius \(cD_l^{-1}\) inside the buffer. The same buffer
transfers a good label to a level \(i+1\) good label after perturbations of order \(O(2^{-l})\).
The product bounds of \cite[Section~6]{O} for polynomial lists apply unchanged, including
normalization of prescribed derivatives.

\section{Oscillatory transfer}\label{sec:f6}

\subsection{The two angular energies}
Use normalized surface measure on the unit sphere. The symbols below use derivatives in the
spanning fields $w_i\partial_{w_j}-w_j\partial_{w_i}$. A differentiated mask of length $l$ and
order $b$ is divided by $D_l^b$. A spatial multiplier has modulus at most one, and the sum of the
orders applied to the factors of a product is bounded independently of $N$. For each fixed
derivative order the size of these products and their derivatives is controlled by the bounds of
Section~\ref{sec:f5}, allowing a polynomial factor in $N$.
Use the energies of \cite[Section~7]{O} with \(w\cdot x\) replaced by \(F(x,w)\). Thus
\[
 \begin{aligned}
 U_X(r,w)&=M_1(a)^{-1}\int_X e^{ir F(x,w)} b_x(w)\,d\rho_1(x),\\
 H^{X,Y}(a,v)&=2^{d(v-a)}\int \Psi(r/2^v)
 \|U_X(r,\cdot)\|_2^2\|U_Y(r,\cdot)\|_2^2\,\frac{dr}{2^v}.
 \end{aligned}
\]
Here \(U_Y\) uses the second law, \(\Psi\) is a smooth nonnegative cutoff supported in
\((1/4,4)\) and at least one on \([1/2,2]\). The common-angle version replaces the two squared
norms by \(|\int \psi(w)U_X\overline{U_Y}\,dw|^2\), with \(|\psi|\le1\); it is bounded by \(H\).
Symbols are bounded spatial multipliers times products of masks with bounded total angular
derivative order normalized by the factors \(D_l\), as in \cite[Section~7]{O}. When an anchor
depth is at most \(a\) its factor is independent of \(x\) on \(X\). It can be removed at bounded
cost in \(H\), only \emph{after} angular Cauchy--Schwarz.

\subsection{From a distance shell to an angular integral}
For separated cells use the center separation of \cite[Section~7]{O}, \(K_d2^{-a}/8\) to
\(4K_d2^{-a}\) in Euclidean coordinates, \(K_d\) a power of two between \(1000(d+1)\) and
\(4000(d+1)\). The same shell conversion holds for the measure pushed under \(D\) with density
\[
 M_1(a)^{-1}M_2(a)^{-1}(2^aD)^{-(d-1)/2} b_x(e(x,y))\overline{b_y(e(x,y))}
\]
against the restricted class product, where initially the masks are undifferentiated. Namely for
\(v-a\ge20\sigma N\) and maximum length \(L\le(v-a)/2+\sigma N\), its squared shell norm on
\([2^{v-1},2^{v+1}]\) times \(2^{-a}\) is at most \(R^{o(1)}\) times the supremum of common-angle
energies with the same lists and a fixed enlarged derivative budget, plus \(O(R^{-T})\) for
arbitrary fixed \(T\). The outer geometry uses \(a=0\) and the two fixed patches.

\subsection{Stationary phase with varying endpoints}
We justify the variable coefficients in this assertion. Write \(n=d-1\), \(\Lambda=rD\),
\(\varphi=\varphi_{x,y}\), and let \(\psi\) equal one near \(e\) and vanish near \(-e\), with
uniform derivative bounds (the directions lie in a small fixed cap). The direct stationary
expansion for a smooth amplitude \(A\) is
\[
 \int e^{ir\varphi(w)}\psi(w)A(w)\,dw
 =\Lambda^{-n/2}e^{i\Lambda}\sum_{j<J}\Lambda^{-j}
       [L_j(x,y)A](e)+
 O_J\big(\Lambda^{-n/2-J}D_*^{2J+C_d}\big),
\]
provided \(\|\nabla^j A\|_\infty\le C_jD_*^j\) to the finite required orders and
\(D_*^2/\Lambda\) is a fixed negative power of \(R\). Here
\(D_*=R^\sigma\max(1,2^LR^{-50\sigma})\). In a fixed angular chart about \(e\), \(L_j\) is a
linear combination of derivatives of order at most \(2j\) with smooth coefficients depending only
on the endpoint pair; \(L_0\) is multiplication by a nonvanishing scalar bounded away from zero.
Indeed Taylor's integral formula at the maximum writes the normalized phase as
\(1-(w-e)^TH(w)(w-e)/2\) in chart coordinates with \(H\) uniformly positive definite on a small
cap. Using its smooth positive square root gives a uniformly invertible change to a quadratic
phase after shrinking the cap. Fourier inversion of the resulting Gaussian oscillatory integral
and Taylor expansion of its Fourier multiplier give the asserted error using
\(\int|\xi|^{2J}|\widehat A_{\rm new}(\xi)|\,d\xi\lesssim D_*^{2J+n+2}\). Away from both critical
points, repeated integration by parts gives arbitrary power accuracy. This argument gives uniform
smooth coefficient bounds in rescaled endpoint coordinates, by Section~\ref{sec:f4}. Without
\(\psi\) include the analogous term at \(-e\) with phase \(-\Lambda\). In that direct expansion
only boundedness and support of coefficients are needed, so local charts may be chosen separately
for each pair.

For the inverse expansion freeze all coefficients of the operators at this pair. Regard the
angular derivative expressions as constant-coefficient polynomials in a fixed coordinate chart
about \(e\). Set \(B_0=L_0^{-1}\), \(B_j=-L_0^{-1}\sum_{i=1}^j L_i B_{j-i}\). These have order
\(\le2j\). Apply the direct expansion to \(\sum_{j<J}\Lambda^{-j}B_j A\) inside the angular
integral, each differential expression on the chart with a fixed cutoff equal to one near the
critical patch. This gives \(e^{i\Lambda}A(e)\) after multiplying by \(\Lambda^{n/2}\), up to
arbitrary power accuracy by increasing \(J\), since \(D_*^2/\Lambda\lesssim R^{-18\sigma}\).
Derivatives act only on \(A\). A common chart is available on the separated cells by their
narrow directions, and all fixed cutoffs can be included in \(\psi\) up to a fixed scalar.
Coordinate derivatives can equivalently be expressed using the smooth spanning fields of
\cite[Section~7]{O} with fixed smooth coefficients.

Take \(A=b_x\overline b_y\). After multiplying by the distance weight the factor is
\[
 (2^aD)^{-n/2}\Lambda^{n/2-j}
     =(r2^{-a})^{n/2-j}(2^aD)^{-j}.
\]
Every frozen coefficient times \((2^aD)^{-j}\) has uniformly bounded smooth norms in the two
rescaled spatial variables on a slightly larger product of cells. A smooth cutoff and Fourier
series on a fixed product torus express it as an absolutely summable sum of separated bounded
spatial factors, uniformly in the cell pair, by taking more than \(2d\) derivatives. The bounded
angular coefficients from the differential words are independent of the spatial variables. Each
Leibniz term keeps every mask or a normalized derivative; the resulting factors from
normalization cost at most \(\max(1,2^LR^{-50\sigma})^{2j}\), paid by \(2^{-j(v-a)}\). There are
polynomially many terms for fixed \(J\). Taking the triangle inequality in radial \(L^2\) and
using \(2^{-a}2^v2^{n(v-a)}=2^{d(v-a)}\) proves the stated shell conversion. Spatial multipliers
need no differentiability. 

\section{Advancing the angular energy}\label{sec:f7}

\begin{prop}[Angular estimate]\label{prop:graph}
We use the following replacement for \cite[Section~8, Graph estimate]{O}. For \(a<p\), \(p-a,L\le
v-p+2\sigma N,\ v-p\ge10\sigma N\), suppose the two symbols impose parallel tests \([g_j,p]\) at
some levels, where \(a\le g_j<p,\ g_j\le a+2\sigma N\). Then \(H\) is bounded by
\[
 R^{-\sum_j(A_{j,p}-A_{j,a})+\min_j k_j(a,p)+O_d(\sigma)+o(1)}
 \max_{P\subset X,Q\subset Y} H^{P,Q}(p,v)+O(R^{-T})                 \tag{2}\label{eq:f2}
\]
where \(P,Q\) are occupied depth-\(p\) children with restricted original symbols. We preserve the
entire masks until passing to positive child integrals.

\end{prop}
\begin{proof}
Split both transforms into depth-\(p\) pieces, extracting factors \(R^{-I_j(a,p)}\). Expand the
two squares and insert independently in each angular integral a nonnegative smooth partition into
caps of radius \(\delta=\min(c_0,2^{a-p}R^{10\sigma})\) with derivatives \(O_j(\delta^{-j})\) and
bounded overlap. In a fixed cap pair use row labels \((P,Q)\) and column labels \((P',Q')\). Drop
any cell-cap with zero integral of squared symbol against its partition weight and spatial law,
since its transform contributes zero. Every remaining cell-cap has an actual point and angle with
a nonzero symbol. For cap centers \(w_j\), let \(z_j,z'_j\) denote row and column spatial cell
centers. Retain an edge if
\[
 |B_{w_j}(z_j)-B_{w_j}(z'_j)|\le T_0\ (j=1,2),
 \quad\left|\sum_j [F(z_j,w_j)-F(z'_j,w_j)]\right|\le T_0,\quad
 T_0=2^{-p}R^{30\sigma}.
\]
The cap and cell uncertainties are \(O(2^{-p}+2^{-a}\delta)=o(T_0)\) by bounded mixed
derivatives. If the last constraint fails, integration by parts in \(r/2^v\) gives arbitrary
decay since \(2^v T_0\ge R^{40\sigma}\). If an angular constraint fails, choose a tangent
coordinate in the direction of the gradient at the center, working in uniformly bounded smooth
frames. The corresponding derivative of the full phase has modulus \(\gtrsim2^vT_0\) on this cap,
and all higher derivatives are \(O_j(2^v2^{-a})\). Repeated integration by parts costs per step
at most a fixed multiple (for each order) of
\[
 \frac{1+D_*+\delta^{-1}+2^{-a}/T_0}{2^v T_0}
 \lesssim R^{-26\sigma}
\]
by the scale inequalities of Proposition~\ref{prop:graph}. Therefore the discarded integrated terms cost \(O(R^{-T})\)
for any fixed \(T\) even after all labels, normalizations and partitions, which cost only fixed
powers. No spatial derivative of any symbol occurs.

For a fixed row first count the possible column cells on the side with smaller \(k_j(a,p)\).
Group them by depth-\(g_j\) ancestors, at cost \(R^{2d\sigma}\). In each group choose one cell
with center \(z\) and witness angle \(w_*\). For any other center \(c\) there, the two angular
constraints and bounded mixed derivatives give
\[
 |B_{w_*}(c)-B_{w_*}(z)|\lesssim T_0+2^{-g_j}\delta
 \lesssim 2^{-p}R^{30\sigma}.
\]
The witness parallel test therefore allows at most \(R^{k_j(g_j,p)+O_d(\sigma)}\) centers in that
group, with \(k_j(g_j,p)\le k_j(a,p)\). Fixing this first choice restricts the other column
center in both \(F\) and \(B\) coordinates to a ball of radius \(O(T_0)\). The uniform inverse
Lipschitz estimate of Section~\ref{sec:f4} leaves \(O(R^{30d\sigma})\) possibilities. The same
bounds hold for column degrees. Applying \(2|uv|\le |u|^2+|v|^2\) to retained row-column
products, then summing caps using the partition, bounds the integral by the degree bound times
the sum of positive row energies. The number of rows costs \(R^{\sum_j I_j(a,p)+O_d(\sigma)}\),
the two squared splitting factors cost \(R^{-2\sum_j I_j(a,p)}\) and the prefactor changes by
\(2^{d(p-a)}\). This proves \eqref{eq:f2}.

\end{proof}

\section{Transfer of the recurrence}\label{sec:f8}

We now justify the geometric hypotheses of the numerical argument in \cite[Section~10]{O}. Use
\cite[Section~9, State reductions]{O} with \(D,e\) and the symbols defined here. For a single
regular class the positive state \(\mathsf D_i(a,t)\) is \(2^{t-a}M(a)^{-4}\) times the
self-collision mass at tolerance \(100(d+1)2^{-t}\) of the distance law from separated depth-a
cells. Restrict both raw endpoint laws jointly to the pairs passing every level-\(i\) test in
\(\mathcal M(a,t)\) at their label \(e\). An angular state is \(H\) on two possibly identical
depth-a cells, at frequency depth \(v\) with retained base \([a_0,t_0]\) containing \([a,v]\) and
\(t_0\le v+\sigma N\). The two symbols have precisely the descriptors of \(\mathcal M(a_0,t_0)\)
anchored deeper than $a$, at index \(i\). We verify the reduction table, multipliers and exactly
the supports it requires. Denote the start in a child by \(a'\). Apart from low steps, each
multiplier has form
\[
 R^{-2(A_{a'}-A_a)+\mathrm{cost}+O_d(\sigma)+o(1)}.
\]

\paragraph{Suffix.} For \(2p>a+t\), in each retained pair of depth-\(p\) subcells \(P,Q\)
take a witness of the good conditions. At the centers, Taylor expansion of \(D\) has remainder
\(O(2^{a-2p})=O(2^{-t})\), by Section~\ref{sec:f1}. Its gradient at the second center \(z\) is
\(-d_x F(z,e_0)\) by first variation, with \(e_0\) the center-pair label. Replacing \(e_0\) by
the witness label costs \(O(2^{a-p})\) in the covector, hence \(O(2^{-t})\) in projected
displacement. The projection test on the full conditional \(Q\) therefore bounds the conditional
self-collision of this linear term by \(B=2^{-(t-p)}R^{A_p-\min_{[p,t]}A+O_d(\sigma)}\). It also
bounds collisions in any translate of the window by \(O(B)\), by binning into \(2^{-t}\)
intervals and Cauchy--Schwarz. Freezing the two first-cell variables gives this bound on the full
conditional distance law. Group the retained subcell pairs by center-distance bins at scale
\(2^{-p}\). The triangle inequality in fine-bin \(\ell^2\) gives squared norm \(\lesssim B\)
times the squared mass of each group, with bounded overlap between groups by the Lipschitz bound.
Every full pair in those cells now passes the child list \(\mathcal M(a,p)\) at level \(i+1\)
because labels change by \(O(2^{a-p})\), the anchors agree and each child length is at most
\((p-a)/2\). The sum of the squared masses is bounded by \(2^{a-p}M(a)^4\mathsf D_{i+1}(a,p)\),
since all distances in one group differ by less than \(100(d+1)2^{-p}\). This yields cost
\(A_p-\min_{[p,t]} A\).

\paragraph{Prefix.} If \(2p\le a+t\), replace the positive restriction by the positive product of
undifferentiated masks and the distance weight of Section~\ref{sec:f6}, dominating the
restriction up to a constant. By the squared sinc kernel estimate of \cite[Section~9, Binning
positive measures]{O}, the positive state is bounded by \(C2^{-a}\) times the squared Fourier
norm of the normalized weighted law up to frequency \(2^t\). Below \(2^a\) the contribution is
\(R^{O_d(\sigma)}\). On a shell at \(v\) with \(t-v\ge\sigma N\), smooth majorization gives a
kernel bounded by \(C2^v(1+2^v|D-D'|)^{-2}\). Its two pair factors are supported on the child
good tests at level \(i+1\) by containment. Binning gives \(\mathsf D_{i+1}(a,v)\) times a
constant with no mass-comparison loss. On higher shells Section~\ref{sec:f6} and \eqref{eq:f2}
with \(g_j=a\) apply since \(L\le(t-a)/2\le v-p+\sigma N\) and \(v-p>10\sigma N\). Removing
reached masks inside the positive angular energy leaves base \([a,t]\), current interval
\([p,v]\), index \(i\), cost \(k(a,p)\).

\paragraph{Direct and near.} For an angular state put \(L_0=\max(L,\lceil10\sigma N\rceil)\) and
\(h=v-2L_0\). If \(h\le a\) and the interval is nonterminal, then \(L=L_0\). Choose a longest
descriptor with anchor \(p\). Its origin contains \([p-L,p+L]\), so \(v-a\le 2L\) and \(p+L\le
t_0\le v+\sigma N\). In particular \(p-a,L\le v-p+2\sigma N\), \(v-p\ge10\sigma N\) and
\(g=\max(a,p-L)\le a+2\sigma N\). The list contains \([g,p]\). Equation \eqref{eq:f2} applies,
with cost \(k(a,p)\), keeping base and index after removing reached masks. If \(h>a\), split the
transforms into depth-\(h\) cells before removing any masks. Terms with both row-column center
displacements at most \(10(d+1)2^{-h}\) have bounded degree. The same square inequality as
Section~\ref{sec:f7} gives zero cost and child start \(h\), base and index unchanged. Only in
this positive child are reached masks removed.

\paragraph{Far.} Otherwise a displacement has distance \(d_+\gtrsim 2^{-h}\), where \(d_+\) is
the larger of the two distances between points within the respective endpoint cells, and \(d_-\)
the smaller. For it \(rd_+\gtrsim2^{2L_0}\) and \(D_*^2/(rd_+)\lesssim R^{-18\sigma}\). Use the
full two-sign direct expansion of Section~\ref{sec:f6} on its angular integral. If \(d_+>2d_-\),
leave the other angular integral exact and integrate in \(r/2^v\) by parts. Its residual phase
derivative has size \(\gtrsim 2^vd_+\) since \(|\varphi|\le D\). In the comparable case expand
both. With \(2^{-n-1}<d_+\le2^{-n}\) take \(b=n+\log_2 K_d\). Then \(a<b\le h+O_d(1)<v\), and
both pairs lie in separated depth-\(b\) cells by the near-Euclidean bounds. The expansion
coefficients after extracting the leading gains have bounded scaled radial derivatives because
\((rd_\pm)^{-j}D_*^{2j}\lesssim1\). Integration by parts bounds the kernel by
\[
 C2^{-(d-1)(v-b)}(1+2^v|d_+-d_-|)^{-2}+O(R^{-T}).
\]
The leading kernel need only be counted on pairs satisfying the level \(i+1\) tests for
\(\mathcal M(b,v)\). Indeed these lists are contained in the retained base, all their anchors
exceed \(b\), and the coefficients evaluate angular derivatives of every original mask at either
\(e\) or \(-e\), both imposing the same tests. This support argument uses the original far
symbols. The depth-\(h\) splitting factors cancel the depth-\(h\) model normalizations before
taking the kernel bound. Hence one may drop the far label restrictions from the positive majorant
and partition directly at \(b\). There are at most \(R^{2I(a,b)+O_d(\sigma)}\) cell quadruples,
since the second member of each pair has boundedly many labels given the first. The two distance
laws in the kernel can be different. By the binning inequality each integral is at most
\(CM(b)^42^{-(v-b)}\max\mathsf D_{i+1}(b,v)\) before the leading stationary gain. Thus the
overall prefactor is
\[
 2^{d(v-a)}M(a)^{-4}2^{-d(v-b)}M(b)^4 R^{2I(a,b)+O_d(\sigma)}
 = R^{-2(A_b-A_a)+O_d(\sigma)}.
\]
This gives the zero-cost far transition.

Terminal intervals of width \(\le100q_0\) have trivial bound \(R^{O_d(\kappa+\sigma)+o(1)}\), by
the model masses and bounded symbols. These are precisely the scalar reductions of
\cite[Section~9]{O}, with the same bounded error and derivative budgets.

\section{Closing the argument}\label{sec:f9}

The following details identify explicitly the numerical input from \cite[Section~10]{O}. On
intervals of width at least \(10q_0\) put \(\mathcal V(J)=\min\{A_i+A_j:i,j\in
J,\ j-i\ge10q_0\}\). Each cost is at most child potential minus parent potential when the child
potential exists, and all potentially positive costs have such a child. For zero cost this is
nesting. For suffix, the later depth \(j\) of a minimizing child pair is in the inner region
where \(A_j\ge A_p\), since the representative blocks miss at most \(2q_0\) at each end of the
originating interval. Replace \(j\) by a minimizer in \([p,t]\). For high prefix replace the
earlier depth by a minimizer on \([a,p]\); that earlier depth is between \(p\) and \(t-10q_0\).
For direct consider nonzero cost and let \([b_0,u_0]\) be the origin. A minimizing depth of
\([a,p]\) has value below \(A_p\) and thus belongs to \([a,b_0+2q_0)\). This implies \(v\le
a+2L<u_0+2q_0\) or the same inequality with a weak final sign, since \(u_0-b_0\ge2L\). Therefore
the earlier child depth lies between \(p\) and \(u_0-8q_0\); replace it as before. All
replacements preserve separation and subtract at least the cost.

The number of non-low steps is \(\le20/\kappa\), since suffix lowers the end by \(q_0\), direct
and high advance to distinct representatives, and each angular episode has at most one far exit.
Every nonterminal near step either passes a maximal anchor or forces a direct step next, since
the next computed \(h\) then equals the new start. Low steps number at most \(1/\sigma\) by end
decrease. This proves the smoothing budget, and all sums of polynomially many options per step
cost \(R^{o(1)}\). At the last interval with defined potential choose two indices \(10q_0\)
apart, each within \(10q_0\) of the final start \(a_f\). Its potential is at most
\(2A_{a_f}+O_d(\kappa)+o(1)\). Telescoping costs and start factors thus gives for an angular root
with current interval and base \([c,N]\), index zero,
\[
 H\le R^{2A_c-\mathcal V([c,N])+O_d(\kappa+\sigma/\kappa)+o(1)}.      \tag{3}\label{eq:f3}
\]
Choose local error powers in advance larger than the branch length times a bound for the absolute
multiplier exponents, plus an arbitrary final power. Only inverse expansions determine persistent
derivative budgets, and they begin with undifferentiated masks. Graph and near steps add no
persistent derivatives, and direct stationary expansions use as many derivatives as necessary
before returning to positive states. This ensures the suprema in \eqref{eq:f3} are uniform for
the required symbols.

\subsection{The outer pair and the limiting measure}
\begin{proof}[Proof of Theorem~\ref{thm:falconer}]
For the outer measures use \cite[Section~11]{O}. With \(\chi=s-S\), the two profiles have
\(A_{j,n}\ge \chi n/N-O_d(\sigma)\). Take \(\beta<\min(\chi/10,1/10)\) and \(c\) the last depth
with \(\min_j A_{j,c}\le\beta\). For small \(\sigma\), \(0<c<N/4\), \(\min_j
k_j(0,c)\le\beta+O_d(\sigma)\), and each \(\mathcal V_j([c,N])\ge2\beta-2d/N\) by Lipschitz
continuity and maximality. Take the undifferentiated level-zero masks for \([0,c]\) parallel and
all tests of \(\mathcal M_j(c,N)\) at each endpoint, evaluated at \(e\) and multiplied to give
\(\Theta_N\) on each class product, setting it to zero on discarded classes. Define
\[
 \alpha_N=D_\#(D^{-(d-1)/2}1_{\Gamma_N}\mu_1\otimes\mu_2),
 \qquad
 \tau_N=D_\#(D^{-(d-1)/2}\Theta_N1_{\Gamma_N}\mu_1\otimes\mu_2).
\]
Here all weights are with respect to the original product. The measures \(\alpha_N\) decrease to
a nonzero law, by Section~\ref{sec:f2} and bounded positive weight. The total variation of
\(\alpha_N-\tau_N\) is \(O(R^{-\eta})\) for some \(\eta>0\): discard the exceptional pairs of
Section~\ref{sec:f3} at loss \(R^\sigma\) for cap bounds, then apply the exceptional test
estimates of Section~\ref{sec:f5} to the restricted opposite \emph{original} law at each fixed
endpoint. A finite constant in the cap estimate is absorbed by using preliminary loss
\(R^{\sigma/2}\). The descriptor and class counts are polynomial in \(N\). Subsets deleted for
this estimate are never inserted as oscillatory multipliers.

For a fixed class pair and one spatial product of \(\Gamma_N\), use Section~\ref{sec:f6} at
\(a=0,v=N\), then \eqref{eq:f2} at \(p=c,\ g_j=0\). The largest nominal length is at most
\(N/2\), and all conditions apply. Remove the reached factors inside \(H\). Cauchy--Schwarz in
the common radial measure bounds \(H\) by the geometric mean of the two independent angular
energies formed by duplicating each endpoint, with no separation required. Apply \eqref{eq:f3}.
The resulting exponent of the squared shell norm is at most
\[
 -A_{1,c}-A_{2,c}+\min_j k_j(0,c)
  +\tfrac12\sum_j(2A_{j,c}-\mathcal V_j([c,N]))
  +O_d(\kappa+\sigma/\kappa)+o(1)
 \le-\beta+O_d(\kappa+\sigma/\kappa)+o(1).
\]
Recombine by the original class weights, of sum at most one on either side, and sum over at most
\(O(R^{2d\omega})\) spatial products, at additional squared-norm cost \(O(R^{4d\omega})\). Choose
successively \(\kappa,\sigma,\omega\) sufficiently small to leave a negative exponent. All bounds
for the rate of deleted mass may depend on these parameters, and need only be positive. Thus
\(\|\widehat{\tau_N}\|_{L^2(2^{N-1}\le|r|\le2^{N+1})}\) is summable.

Finally take smooth low passes \(Q_j\) equal to one on frequencies up to \(2^j\) and zero from
\(2^{j+1}\), by dilation, and \(P_j=Q_j-Q_{j-1}\). The sums of \(P_j\tau_j\) and
\(P_j(\alpha_j-\tau_j)\) converge absolutely in \(L^2\) and \(L^1\), respectively. For
\(\alpha=\lim\alpha_j\), the remaining finite sum \(\sum_{j=J}^M P_j(\alpha_j-\alpha)\) equals
\[
 \sum_{n\ge J}(Q_{\min(M,n)}-Q_{J-1})(\alpha_n-\alpha_{n+1}).
\]
This converges in \(L^1\) as \(M\to\infty\) by uniform \(L^1\) kernel bounds and summable total
variation of the positive differences. Hence \(Q_M\alpha\) converges locally in \(L^1\) and
distributionally to \(\alpha\). The nonzero law \(\alpha\) is absolutely continuous and supported
on the compact distance set, proving the conclusion.

\end{proof}

\end{document}